\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.08,0.18,0.38}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Quadratic Strictly Positive Real Factors of Stable Transfer Functions},pdfauthor={Jinlin Wang and Zhenyu Sun}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CP}{\C_+}
\newcommand{\CM}{\C_-}
\newcommand{\PP}{\mathbb P}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SPR}{\mathrm{SPR}}
\newcommand{\Sn}[1]{\mathcal S_{#1}}
\newcommand{\Inv}{\mathcal I}

\newcommand{\Res}{\operatorname{Res}}

\newcommand{\halfcompact}{K_+}
\newcommand{\real}{\operatorname{Re}}

\setlist[enumerate]{leftmargin=2.1em,itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.8em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\title{Quadratic Strictly Positive Real Factors\\of Stable Transfer Functions}
\author{Jinlin Wang \and Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We characterize factorizations \(G=G_0\circ H\) in which \(G\) and \(G_0\)
are stable, minimum-phase, biproper real-rational functions with simple poles
and zeros and positive gains at infinity, and \(H\) is a quadratic strictly
positive real function. Classical rational decomposition identifies the
quadratic right-factor classes with real M\"obius involutions fixing \(G\).
Within each class, we parameterize all normalized representatives and eliminate
the scaling parameter and the frequency variable. The resulting sign conditions
involve univariate polynomials of degree at most four. They determine all
feasible denominator intervals and all factorizations in the class; for
real-algebraic input, they give an exact decision procedure. We also give a
scaling that maximizes the smaller of the inner positive-real margin and the
outer spectral margin for a fixed denominator. For quadratic input, existence
is equivalent to strict positive realness of \(G\) and to an explicit coefficient
inequality. Examples exhibit a disconnected feasible parameter set, separate
algebraic and analytic obstructions, and a quartic input with exactly three
admissible classes.
\end{abstract}


\section{Introduction}

Positive-real functions arise in the analysis and synthesis of passive
networks~\cite{AndersonVongpanitlerd1973}. Substituting strictly positive
real functions for the Laplace variable has been studied in stabilization,
robustness, and composition problems; see
\cite{FernandezAnaya1999,FernandezAnayaMartinezGarciaKucera2003,
FernandezAnayaFloresGodoyRodriguezPalacios2010}.
State-space realizations of rational compositions and applications to electrical
circuits and feedback networks are developed in
\cite{AlpayLewkowicz2019}.
The associated inverse problem asks whether a given transfer function is itself
a composition with a positive-real inner function.

Fern\'andez-Anaya and Mart\'inez-Garc\'ia formulate this inverse question
in~\cite[Problem~1.1, Problem~2]{FernandezAnayaMartinezGarcia2004}.
Their formulation seeks an inner
function in \(\SPR_0\), the strictly positive real class of relative degree
zero, and asks for its largest possible denominator degree. We study quadratic
inner factors and require the outer function to be stable, minimum-phase,
and biproper. The input has the same spectral properties and has simple
poles and zeros. We also require positive gains at infinity. These are the
conditions imposed throughout this paper. An example in Section~\ref{sec:analytic-failure}
shows that the condition on the outer factor changes the existence question.

At the algebraic level, rational decomposition is governed by intermediate
fields and M\"obius reparametrization. Algorithms and structural results are
given in \cite{Zippel1991,AlonsoGutierrezRecio1995,AyadFleischmann2008}.
For a quadratic right factor, the corresponding function-field extension has
a unique nontrivial automorphism. Thus algebraic quadratic factor classes
correspond to involutions in the fixing group of the input rational function.
We use this classical correspondence and the fixing-group viewpoint of
\cite{GutierrezRubioSevilla2008} to separate the finite algebraic choice from
the analytic existence question within each class.

For a fixed algebraic class, the analytic constraints reduce to a problem in
one real parameter. If the corresponding involution is
\[
 \tau(s)=-\frac{bs+c}{as+b},\qquad b^2-ac\ne0,
\]
every quadratic representative normalized by \(H(\infty)=1\) has the form
\[
 H(s)=1-t\frac{as+b}{s^2+d_1s+d_0},
 \qquad c=bd_1-ad_0.
\]
The denominator has one free real parameter. We eliminate \(t\) by comparing
the real parts of \((as+b)/(s^2+d_1s+d_0)\) on the input spectrum and on the
imaginary axis. We then eliminate the frequency variable by a quadratic
positivity test. The final conditions involve univariate polynomials of degree
at most four in the remaining denominator parameter.

The spectral separation criterion in Theorem~\ref{thm:separation} gives the
full interval of admissible scalings for each denominator.
Theorem~\ref{thm:quartic} expresses denominator feasibility by polynomial
signs, and Corollary~\ref{cor:complete} combines this criterion with the
finite algebraic classification. There are at most \(n-1\) quadratic
classes for an input of degree \(n\). Proposition~\ref{prop:margin} selects
an optimal scaling for each feasible denominator, and
Theorem~\ref{thm:algorithm} gives an exact procedure for real-algebraic input.
The quadratic-input criterion and examples in
Sections~\ref{sec:lowdegree} and~\ref{sec:examples} describe both existence
and the distinct algebraic and analytic obstructions.

The algebraic classification uses the classical degree law and the
intermediate-field correspondence. Our analysis determines which
representatives in each class satisfy the simultaneous positive-real and
outer spectral constraints, and reconstructs every such factorization.

\section{The constrained problem and algebraic candidates}
\label{sec:algebra}

\subsection{Transfer functions and normalization}

Write
\[
 \CP=\{s\in\C:\real s>0\},\qquad
 \CM=\{s\in\C:\real s<0\},\qquad
 \halfcompact=\overline{\CP}\cup\{\infty\}\subset\PP^1(\C).
\]
A real polynomial is Hurwitz if all its roots lie in \(\CM\).
The degree of a reduced rational function \(P/Q\) is
\(\max(\deg P,\deg Q)\). For a proper scalar transfer function this is its
McMillan degree. A rational function is biproper if its numerator and
denominator have equal degrees.

\begin{definition}\label{def:classes}
For \(n\ge1\), let \(\Sn n\) be the class of real-rational functions of
degree \(n\) that are biproper, have all poles and zeros simple and in
\(\CM\), and satisfy \(G(\infty)>0\). Numerators and denominators are
always reduced.

A real-rational function \(H\) belongs to \(\SPR_0\) if it is biproper, its
denominator is Hurwitz,
\[
 \real H(i\omega)>0\quad(\omega\in\R),\qquad H(\infty)>0.
\]
The subclass of rational degree two is denoted by \(\SPR_0^{(2)}\).
The poles and zeros of an inner function in \(\SPR_0^{(2)}\) may be repeated.
\end{definition}

This is the rational frequency-domain convention for strict positive realness
used here. The positive value at infinity supplies a uniform strict margin
on the compactified imaginary axis.

\begin{lemma}[Half-plane property]\label{lem:halfplane}
If \(H\in\SPR_0\), then \(H\) is analytic on a neighborhood of
\(\halfcompact\), and
\[
 \min_{s\in\halfcompact}\real H(s)>0.
\]
In particular, every solution of \(H(s)=\alpha\), with \(\real\alpha<0\),
lies in \(\CM\).
\end{lemma}
\begin{proof}
The denominator is Hurwitz and \(H\) is analytic at infinity. The continuous
boundary values on \(i\R\cup\{\infty\}\) have a positive minimum.
The harmonic minimum principle, applied after a Cayley map from the half-plane
to the disk, gives the same lower bound in the half-plane. Compactness then
gives the assertion on \(\halfcompact\).
\end{proof}

\begin{definition}\label{def:factorization}
An admissible quadratic factorization of \(G\in\Sn n\) is an identity
\[
 G=G_0\circ H,\qquad H\in\SPR_0^{(2)},\qquad G_0\in\Sn m
\]
for some \(m\ge1\). Two such factorizations are equivalent if
\[
 \widetilde H=\phi\circ H,\qquad
 \widetilde G_0=G_0\circ\phi^{-1}
\]
for a real M\"obius transformation \(\phi\).
Let \(\mathcal F_2(G)\) denote the set of equivalence classes.
\end{definition}

The standard degree law for rational composition
\cite[Lemma~1.1]{AyadFleischmann2008} gives \(n=2m\). If
\(r=H(\infty)>0\), the replacement
\[
 H^\sharp=H/r,\qquad G_0^\sharp(w)=G_0(rw)
\]
preserves all the conditions and yields \(H^\sharp(\infty)=1\).
Hence it suffices to classify normalized representatives. A real M\"obius
transformation relating two normalized representatives fixes \(1\);
normalization does not select a unique representative in a class.

\subsection{Quadratic factors and involutions}

Define
\[
 \Gamma_G=\{\gamma\in\PGL_2(\R):G\circ\gamma=G\},
 \qquad
 \Inv(G)=\{\tau\in\Gamma_G:\tau^2=\mathrm{id},\ \tau\ne\mathrm{id}\}.
\]

\begin{proposition}[Classical quadratic correspondence]\label{prop:fixedfield}
The equivalence classes of real rational decompositions
\(G=F\circ J\) with \(\deg J=2\), without analytic constraints on \(F,J\),
are in bijection with \(\Inv(G)\).
For \(\tau\in\Inv(G)\), the corresponding field is
\[
 \R(J)=\R(s)^{\langle\tau\rangle}.
\]
\end{proposition}
\begin{proof}
The degree formula for function fields gives
\([\R(s):\R(J)]=2\). In characteristic zero this quadratic extension has a
unique nonidentity automorphism \(\tau\). Every \(\R\)-automorphism of
\(\R(s)\) is a real M\"obius transformation, so \(J\circ\tau=J\), and then
\(G\circ\tau=G\).

Conversely, an involution has a trace-zero matrix representative and can be
written
\begin{equation}\label{eq:tau}
 \tau(s)=-\frac{bs+c}{as+b},\qquad
 [a:b:c]\in\RP^2,\qquad \delta:=b^2-ac\ne0.
\end{equation}
Indeed its matrix square is a scalar matrix, and the Cayley--Hamilton identity
forces trace zero for a nonidentity projective transformation. If \(a\ne0\),
the invariant function
\[
 J_\tau(s)=s+\tau(s)=\frac{as^2-c}{as+b}
\]
has degree two: its numerator does not vanish at \(-b/a\), since its value
there is \(\delta/a\). If \(a=0\), then \(b\ne0\), and the invariant polynomial
\[
 J_\tau(s)=s^2+(c/b)s
\]
has degree two. In either case the quadratic extension
\(\R(s)/\R(J_\tau)\) has automorphism \(\tau\), and its fixed field is
\(\R(J_\tau)\). Thus \(G=F\circ J_\tau\) for a real rational function \(F\).

Two degree-two generators of the same field differ by a degree-one real
rational function, hence by a real M\"obius transformation. This proves the
bijection. The general intermediate-field and fixing-group formulation is
given in \cite{AyadFleischmann2008,GutierrezRubioSevilla2008}.
\end{proof}

\begin{proposition}[Finiteness]\label{prop:finite}
For \(G\in\Sn n\), the group \(\Gamma_G\) acts freely on the pole set of \(G\).
Consequently
\[
 |\Gamma_G|\mid n,\qquad
 |\Inv(G)|\le n-1,\qquad |\mathcal F_2(G)|\le n-1.
\]
If \(n\) is odd, \(\Inv(G)\) and \(\mathcal F_2(G)\) are empty.
Every involution in \(\Inv(G)\) pairs the poles and the zeros of \(G\)
without fixed points.
\end{proposition}
\begin{proof}
The identity \(G\circ\gamma=G\) implies that \(\gamma\) permutes the poles.
If \(\gamma\) fixes a simple pole \(p\), the function \(1/G\) has nonzero
derivative at \(p\), and is locally one-to-one. The identity
\((1/G)\circ\gamma=1/G\) forces \(\gamma\) to be the identity near \(p\),
and therefore globally. The map \(\gamma\mapsto\gamma(p)\) is consequently
injective. Thus the group is finite, and each pole orbit has
\(|\Gamma_G|\) elements. This proves divisibility and the bounds.
An involution acts without fixed points on the pole set, so \(n\) is even.
The same local argument applied to a simple zero proves the last statement.
\end{proof}

The finite classification above concerns factor classes. Each admissible class
can contain a continuum of normalized representatives. The remaining sections
determine this continuous family exactly.

\subsection{Candidate extraction from poles, zeros, or coefficients}

Let \(P(G)\) and \(Z(G)\) denote the pole and zero sets. The graph of
\eqref{eq:tau}, in affine coordinates, is
\begin{equation}\label{eq:graph}
 q_\tau(u,v):=auv+b(u+v)+c=0.
\end{equation}
It is nondegenerate because \(\delta\ne0\).
When \(a=0\) this polynomial is affine-linear; its projective graph still
has bidegree \((1,1)\).

\begin{proposition}[A finite candidate list]\label{prop:enumeration}
Fix \(p\in P(G)\) and \(z\in Z(G)\). For each
\[
 p'\in P(G)\setminus\{p\},\qquad
 z'\in Z(G)\setminus\{z\},
\]
solve
\begin{equation}\label{eq:two-pairs}
 \begin{pmatrix}
 pp'&p+p'&1\\ zz'&z+z'&1
 \end{pmatrix}
 \begin{pmatrix}a\\ b\\ c\end{pmatrix}=0
\end{equation}
over \(\R\), interpreting complex equations through their real and imaginary
parts. Each system produces at most one real projective candidate.
After duplicates are removed, retain precisely those candidates for which
\(\tau\) pairs both \(P(G)\) and \(Z(G)\) without fixed points.
The retained set is \(\Inv(G)\). At most \((n-1)^2\) candidates are generated.
\end{proposition}
\begin{proof}
The two rows in \eqref{eq:two-pairs} are linearly independent over \(\C\).
Otherwise their last coordinates imply equality of the rows. The two pairs
would have equal sums and products, hence would be the same unordered pair,
contrary to \(P(G)\cap Z(G)=\varnothing\). The real kernel therefore has
dimension at most one.

Any nonzero solution is nondegenerate. If \(a\ne0\) and \(b^2=ac\), then
\[
 q_\tau(u,v)=\frac{(au+b)(av+b)}a.
\]
Both disjoint pairs in \eqref{eq:two-pairs} would have to contain \(-b/a\),
which is impossible. If \(a=0\) and \(b^2=ac\), then \(b=0\), and the equations
force \(c=0\).

Every element of \(\Inv(G)\) occurs by taking \(p'=\tau(p)\) and
\(z'=\tau(z)\). Conversely, if a candidate passes the pairing test, then
\(G\circ\tau\) and \(G\) have the same divisor on \(\PP^1\), so
\(G\circ\tau=\lambda G\) for a nonzero constant \(\lambda\).
A nonidentity involution has two distinct fixed points on \(\PP^1(\C)\).
Neither is a pole or zero of \(G\), by the pairing test. Evaluation at either
fixed point gives \(\lambda=1\); this is also valid at infinity because
\(G(\infty)\) is finite and nonzero.
\end{proof}

\begin{proposition}[Coefficient recognition]\label{prop:bivariate}
Write \(G=P/Q\) in reduced form and put
\begin{equation}\label{eq:BG}
 B_G(u,v)=\frac{P(u)Q(v)-P(v)Q(u)}{u-v}.
\end{equation}
The elements of \(\Inv(G)\) correspond exactly to the factors of \(B_G\) of
the form
\[
 auv+b(u+v)+c,\qquad a,b,c\in\R,\qquad b^2-ac\ne0,
\]
taken up to nonzero real multiples.
\end{proposition}
\begin{proof}
Such a polynomial is irreducible over \(\C\) and defines the graph
\(v=\tau(u)\). If \(G\circ\tau=G\), the numerator in \eqref{eq:BG}
vanishes on that graph. The graph polynomial divides it, and is coprime
to \(u-v\); hence it divides \(B_G\). Conversely, a factor of the indicated
form gives \(G\circ\tau=G\) by substitution. The resulting rational identity
extends to \(\PP^1\), including the points omitted by the affine formula.
\end{proof}

The numerator in \eqref{eq:BG} is the near-separated polynomial used in
rational decomposition; see \cite{AlonsoGutierrezRecio1995,AyadFleischmann2008}.
Division by the diagonal factor isolates the nontrivial fiber relations.
For exact rational input, real involutions may have real-algebraic coefficients.
A coefficient-based implementation must therefore allow real-algebraic
extensions. Factorization over \(\Q\) alone need not expose all real
quadratic classes.

\section{Normalized representatives of a quadratic class}
\label{sec:representatives}

Fix \(\tau\in\Inv(G)\), and fix a representative \((a,b,c)\) in
\eqref{eq:tau}. A set \(T_\tau\) containing one point from each pole pair
and one point from each zero pair has cardinality \(n\).
We first describe every normalized inner function in this class. Its values
on \(T_\tau\) will then determine the outer poles and zeros.

\begin{lemma}[Normalized representatives]\label{lem:normal-form}
Every real degree-two biproper function \(H\) with \(H(\infty)=1\) and
\(H\circ\tau=H\) has a unique expression
\begin{equation}\label{eq:normal-form}
 H_{D,t}(s)=1-tL_D(s),\qquad
 L_D(s)=\frac{as+b}{D(s)},\qquad
 D(s)=s^2+d_1s+d_0,
\end{equation}
where
\begin{equation}\label{eq:den-line}
 t\ne0,\qquad c=bd_1-ad_0.
\end{equation}
Conversely, \eqref{eq:normal-form}--\eqref{eq:den-line} define such a function.
Moreover,
\begin{equation}\label{eq:resultant}
 \Res_s\bigl(D-t(as+b),D\bigr)=t^2(b^2-ac)\ne0.
\end{equation}
\end{lemma}
\begin{proof}
Write \(H=N/D\) as a reduced ratio of monic quadratics,
\(N=s^2+n_1s+n_0\). Direct expansion gives
\[
 N(u)D(v)-N(v)D(u)
 =(u-v)\bigl(Auv+B(u+v)+C\bigr),
\]
where
\[
 A=d_1-n_1,\quad B=d_0-n_0,\quad
 C=n_1d_0-n_0d_1=Bd_1-Ad_0.
\]
The nontrivial fiber graph is the graph of \(\tau\), so
\((A,B,C)=t(a,b,c)\) for a unique nonzero real \(t\).
This gives \eqref{eq:normal-form} and \eqref{eq:den-line}.
Conversely, the same expansion gives the prescribed graph.

To compute the resultant, use \(N-D=-t(as+b)\). If \(a\ne0\),
the possible common root is \(-b/a\), and
\[
 a^2D(-b/a)=b^2-abd_1+a^2d_0=b^2-ac.
\]
The resultant is \(t^2(b^2-ac)\). If \(a=0\), then \(b\ne0\);
\(N-D=-tb\) gives the same formula. Hence the functions in the converse
are reduced and have degree two. Uniqueness follows from their monic
numerator and denominator.
\end{proof}

The involution fixes precisely the ramification points of \(H\).
At finite points they satisfy \(as^2+2bs+c=0\). By
Proposition~\ref{prop:finite}, none belongs to \(P(G)\cup Z(G)\).

For a single real denominator parameter \(\theta\), use one of the following
two projective normalizations:
\begin{equation}\label{eq:charts}
\begin{array}{c|c|c|c}
 \text{Representative}&d_1(\theta)&d_0(\theta)&\Theta_\tau\\ \hline
 a=1&\theta&b\theta-c&
       \{\theta:\theta>0,\ b\theta-c>0\}\\
 a=0,\ b=1&c&\theta&
       (0,\infty)\text{ if }c>0,\ \varnothing\text{ if }c\le0 .
\end{array}
\end{equation}
Thus \(\Theta_\tau\) is exactly the set of Hurwitz denominators in the
normalized class. Both rows are needed, including the affine involutions
in the second row.

\begin{lemma}[Quadratic SPR test]\label{lem:spr-test}
Let
\[
 H(s)=\frac{s^2+n_1s+n_0}{s^2+d_1s+d_0}
\]
be reduced, with \(d_1,d_0>0\). Set
\[
 p=n_1d_1-n_0-d_0,\qquad r=n_0d_0.
\]
Then \(H\in\SPR_0^{(2)}\) if and only if
\begin{equation}\label{eq:spr-test}
 r>0,\qquad \bigl(p\ge0\ \text{or}\ p^2<4r\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For \(x=\omega^2\),
\[
 \real H(i\omega)
 =\frac{x^2+px+r}{(d_0-x)^2+d_1^2x}.
\]
The denominator is positive for \(x\ge0\). The numerator is positive on
\([0,\infty)\) precisely when \(r>0\) and either its vertex lies at a
nonpositive point, \(p\ge0\), or its minimum \(r-p^2/4\) is positive.
\end{proof}

\begin{proposition}[Spectral reconstruction]\label{prop:reconstruction}
Fix \(\tau\in\Inv(G)\) and a representative \(H_{D,t}\) from
Lemma~\ref{lem:normal-form}. Suppose \(H_{D,t}\in\SPR_0^{(2)}\) and
\begin{equation}\label{eq:spectral}
 D(z)\ne0,\qquad \real H_{D,t}(z)<0
 \quad(z\in T_\tau).
\end{equation}
Let \(\alpha_1,\ldots,\alpha_m\) be its values on the pole pairs and
\(\beta_1,\ldots,\beta_m\) its values on the zero pairs, where \(m=n/2\).
Then the unique outer factor is
\begin{equation}\label{eq:outer}
 G_{0,D,t}(w)=\kappa_{D,t}
       \prod_{j=1}^m\frac{w-\beta_j}{w-\alpha_j},
 \qquad
 \kappa_{D,t}=G(\infty)
       \prod_{j=1}^m\frac{1-\alpha_j}{1-\beta_j}.
\end{equation}
It belongs to \(\Sn m\), and \(G=G_{0,D,t}\circ H_{D,t}\).
Conversely, every normalized admissible factorization in the class of
\(\tau\) satisfies \eqref{eq:spectral} and is obtained in this way.
\end{proposition}
\begin{proof}
The identity \(H_{D,t}\circ\tau=H_{D,t}\) shows that if a representative
point is not a pole of \(H_{D,t}\), neither is its partner.
Each prescribed pair consists of two different points and is invariant
under \(\tau\); it is therefore a fiber of the degree-two function \(H_{D,t}\).
Different pairs have different values, since a degree-two map cannot have
four distinct points in one fiber. This also separates pole values from
zero values. The two lists are invariant under conjugation, since \(H_{D,t}\)
and \(G\) have real coefficients. Their values lie in \(\CM\).
Thus \eqref{eq:outer} is real-rational, has simple separated poles and zeros
in \(\CM\), and has positive leading gain: each negative real value contributes
a positive factor \(1-\alpha_j\) or \(1-\beta_j\), and each nonreal conjugate
pair contributes a squared modulus.

The composition in \eqref{eq:outer} has exactly the prescribed pole and zero
fibers, all simple. Poles of \(H_{D,t}\) produce neither poles nor zeros of
the composition because \(G_{0,D,t}(\infty)=\kappa_{D,t}\ne0,\infty\).
At infinity the composition equals \(G_{0,D,t}(1)=G(\infty)\).
Equality of divisors and of the value at infinity proves the identity.
Uniqueness follows because substitution by a nonconstant rational function
is injective. The converse follows from the actual outer poles and zeros.
\end{proof}

\section{A one-parameter analytic criterion}
\label{sec:analytic}

\subsection{Eliminating the scaling parameter}

For \(H_{D,t}=1-tL_D\), strict positive realness requires
\(t\real L_D(i\omega)<1\), whereas the outer spectral constraints require
\(t\real L_D(z)>1\). Thus a common scaling exists exactly when the spectral
values lie strictly on one side of the boundary range of \(\real L_D\).

Fix a Hurwitz denominator \(D\) satisfying \eqref{eq:den-line}.
On the compactified imaginary axis put
\begin{equation}\label{eq:boundary-extrema}
 m_D=\min_{\omega\in\R\cup\{\infty\}}\real L_D(i\omega),
 \qquad
 M_D=\max_{\omega\in\R\cup\{\infty\}}\real L_D(i\omega).
\end{equation}
The values are finite and attained, and \(m_D\le0\le M_D\), since
\(L_D(\infty)=0\).
When \(D(z)\ne0\) for \(z\in T_\tau\), put
\begin{equation}\label{eq:spectrum-extrema}
 r_z(D)=\real L_D(z),\qquad
 r_-(D)=\min_{z\in T_\tau}r_z(D),\qquad
 r_+(D)=\max_{z\in T_\tau}r_z(D).
\end{equation}

\begin{theorem}[Spectral separation and all scaling intervals]
\label{thm:separation}
For the fixed denominator \(D\), an admissible normalized factorization
exists if and only if \(D(z)\ne0\) on \(T_\tau\) and one of the following
strict separation conditions holds:
\begin{align}
 r_-(D)&>M_D,\label{eq:positive-separation}\\
 r_+(D)&<m_D.\label{eq:negative-separation}
\end{align}
The two conditions are mutually exclusive. All corresponding scaling parameters
are, respectively,
\begin{align}
 \mathcal J_D^+
   &=\left(\frac1{r_-(D)},\,\frac1{M_D}\right),
       &&\text{under \eqref{eq:positive-separation}},\label{eq:tplus}\\
 \mathcal J_D^-
   &=\left(\frac1{m_D},\,\frac1{r_+(D)}\right),
       &&\text{under \eqref{eq:negative-separation}}.\label{eq:tminus}
\end{align}
In these formulas \(1/M_D=+\infty\) when \(M_D=0\), and
\(1/m_D=-\infty\) when \(m_D=0\).
\end{theorem}
\begin{proof}
The frequency inequalities for \(H_{D,t}=1-tL_D\) give the open interval
\[
 \frac1{m_D}<t<\frac1{M_D},
\]
with the stated conventions. Its point \(t=0\) represents a constant
function and will be excluded by the spectral inequalities.
Those inequalities are exactly
\[
 t\,r_z(D)>1\qquad(z\in T_\tau).
\]
If \(t>0\), they require \(r_-(D)>0\) and \(t>1/r_-(D)\).
Intersection with the SPR interval is nonempty precisely when
\(r_-(D)>M_D\), and gives \eqref{eq:tplus}. If \(t<0\), they require
\(r_+(D)<0\) and \(t<1/r_+(D)\), giving \eqref{eq:negative-separation}
and \eqref{eq:tminus}. Since \(m_D\le0\le M_D\), both separation
conditions cannot hold. Proposition~\ref{prop:reconstruction} completes
the proof.
\end{proof}

The extrema in this theorem require only a quadratic equation. Set
\begin{equation}\label{eq:efqr}
 e=ad_1-b,\qquad f=bd_0,\qquad
 q=d_1^2-2d_0,\qquad r=d_0^2.
\end{equation}
For \(x=\omega^2\),
\begin{equation}\label{eq:R}
 \real L_D(i\omega)=R_D(x)
      :=\frac{ex+f}{x^2+qx+r}.
\end{equation}
The denominator equals \((d_0-x)^2+d_1^2x>0\).
Consequently \(m_D,M_D\) are obtained by evaluating \(R_D\) at \(0\),
at infinity with value zero, and at the nonnegative real roots of
\begin{equation}\label{eq:critical-frequencies}
 ex^2+2fx+fq-er=0.
\end{equation}
This follows by differentiating \eqref{eq:R}.
When \(e=0\), the equation is linear; \(e=f=0\) is excluded by
\(d_0,d_1>0\) and \((a,b)\ne(0,0)\).

\subsection{Eliminating the frequency variable}

The difference between a spectral value and a boundary value has a quadratic
numerator in \(x=\omega^2\). Testing the strict sign of this difference on
the compactified interval \([0,\infty]\) eliminates \(x\), leaving only
the denominator parameter.

Use one of the normalized charts in \eqref{eq:charts}, and regard \(D=D_\theta\)
as a function of its single parameter. For \(z\in T_\tau\), define the real
polynomials
\begin{align}
 U_z(\theta)
    &=\real\bigl((az+b)\overline{D_\theta(z)}\bigr),
 &V_z(\theta)&=|D_\theta(z)|^2,\label{eq:UV}\\
 B_z(\theta)&=qU_z-eV_z,
 &C_z(\theta)&=rU_z-fV_z,\label{eq:BC}\\
 E_z(\theta)&=4U_zC_z-B_z^2.\label{eq:E}
\end{align}
Here \(e,f,q,r\) are evaluated at \(d_0(\theta),d_1(\theta)\).

\begin{theorem}[Univariate polynomial criterion]\label{thm:quartic}
Fix \(\tau\in\Inv(G)\). A parameter \(\theta\in\Theta_\tau\) admits an
admissible normalized factorization in its class if and only if either
\begin{equation}\label{eq:positive-poly}
 \left.
 \begin{aligned}
 U_z&>0,\qquad C_z>0,\\
 B_z&\ge0\quad\text{or}\quad E_z>0
 \end{aligned}
 \right\}
 \quad\text{for every }z\in T_\tau,
\end{equation}
or
\begin{equation}\label{eq:negative-poly}
 \left.
 \begin{aligned}
 U_z&<0,\qquad C_z<0,\\
 B_z&\le0\quad\text{or}\quad E_z>0
 \end{aligned}
 \right\}
 \quad\text{for every }z\in T_\tau.
\end{equation}
These are respectively the positive and negative branches of
Theorem~\ref{thm:separation}. In either chart,
\begin{equation}\label{eq:degrees}
 \deg_\theta U_z\le1,\quad
 \deg_\theta V_z\le2,\quad
 \deg_\theta B_z\le2,\quad
 \deg_\theta C_z\le2,\quad
 \deg_\theta E_z\le4.
\end{equation}
The strict signs of \(U_z\) automatically exclude \(D_\theta(z)=0\).
\end{theorem}
\begin{proof}
If \(D(z)=0\), then \(U_z=V_z=0\), so neither set of conditions holds.
Otherwise \(V_z>0\), and
\[
 r_z(D)-R_D(x)
 =\frac{U_zx^2+B_zx+C_z}
        {V_z(x^2+qx+r)}.
\]
The condition \(r_z(D)>M_D\) includes strict separation from
\(R_D(\infty)=0\). It is therefore equivalent to \(U_z>0\) and positivity
of the numerator polynomial for every \(x\ge0\). For \(U>0\),
\[
 Ux^2+Bx+C>0\quad(x\ge0)
 \quad\Longleftrightarrow\quad
 C>0,\quad B\ge0\ \text{or}\ B^2<4UC.
\]
The difference is continuous on \([0,\infty]\) and has positive limit
\(U_z/V_z\) at infinity, so this positivity gives a uniform positive gap.
This gives \eqref{eq:positive-poly}. Applying the same test to
\(-U_zx^2-B_zx-C_z\) gives \eqref{eq:negative-poly}.

We verify the degree cancellations explicitly. In the chart \(a=1\),
write
\[
 u_1=|z+b|^2,\qquad
 u_0=\real\bigl((z+b)\overline{z^2-c}\bigr),\qquad
 v_0=|z^2-c|^2.
\]
Then
\[
 U_z=u_1\theta+u_0,\qquad
 V_z=u_1\theta^2+2u_0\theta+v_0.
\]
Substitution gives
\begin{align}
 B_z={}&-(u_0+bu_1)\theta^2
          +(2cu_1-v_0)\theta+2cu_0+bv_0,\label{eq:B-expanded}\\
 C_z={}&-(b\theta-c)
       \bigl((bu_0+cu_1)\theta+cu_0+bv_0\bigr).\label{eq:C-expanded}
\end{align}
In the chart \(a=0,b=1\), set
\[
 \eta=\real(z^2+cz),\qquad \nu=|z^2+cz|^2.
\]
Then
\begin{align*}
 U_z&=\theta+\eta,&
 V_z&=\theta^2+2\eta\theta+\nu,\\
 B_z&=-\theta^2+c^2\theta+c^2\eta+\nu,&
 C_z&=-\theta(\eta\theta+\nu).
\end{align*}
All the stated degree bounds follow.
\end{proof}

\begin{corollary}[Complete characterization]\label{cor:complete}
Let \(G\in\Sn n\). Its admissible quadratic factorization classes are in
bijection with those \(\tau\in\Inv(G)\) for which the univariate conditions
\eqref{eq:positive-poly} or \eqref{eq:negative-poly} have a solution in
\(\Theta_\tau\).
For each such class, \eqref{eq:charts}, \eqref{eq:tplus}--\eqref{eq:tminus},
and \eqref{eq:outer} give all normalized admissible factorizations.
\end{corollary}
\begin{proof}
Every admissible factorization can be normalized, determines an involution
by Proposition~\ref{prop:fixedfield}, and has the form in
Lemma~\ref{lem:normal-form}. Theorems~\ref{thm:separation}
and~\ref{thm:quartic} give the necessary and sufficient analytic conditions.
Proposition~\ref{prop:reconstruction} supplies the unique outer function.
Two normalized inner functions are equivalent exactly when their involutions
agree, by Proposition~\ref{prop:fixedfield}.
\end{proof}

\subsection{Feasible intervals and their endpoints}
\label{sec:intervals}

Let \(\mathcal E_\tau\subset\Theta_\tau\) be the denominator parameters
satisfying Theorem~\ref{thm:quartic}.

\begin{proposition}[Interval structure]\label{prop:intervals}
The set \(\mathcal E_\tau\) is an open semialgebraic subset of \(\R\).
It is a finite union of open intervals and has at most \(9n+3\)
connected components. Each finite endpoint is a root of a nonzero polynomial
among
\begin{equation}\label{eq:cut-polys}
 d_0,\ d_1,\quad
 U_z,\ B_z,\ C_z,\ E_z\quad(z\in T_\tau).
\end{equation}
If \(G\) has real-algebraic coefficients, the set \(\mathcal E_\tau\)
and all its finite endpoints can be determined exactly by univariate
real-root isolation and sign evaluation.
\end{proposition}
\begin{proof}
The polynomial conditions give semialgebraicity. For openness, take a feasible
parameter. In a sufficiently small neighborhood the denominator remains
Hurwitz and is nonzero at all \(z\in T_\tau\). The functions
\(L_{D_\theta}\) depend continuously on \(\theta\), uniformly on the compactified
imaginary axis. This follows either from continuity on that compact set or
from a uniform expansion at infinity. Hence \(m_D,M_D,r_-,r_+\) are
continuous there. The strict conditions in
Theorem~\ref{thm:separation} persist.

Delete identically zero polynomials from the list \eqref{eq:cut-polys},
while recording their zero sign in the logical conditions.
The remaining polynomials have at most
\[
 2+n(1+2+2+4)=9n+2
\]
distinct real roots in total. On every complementary open interval all
their signs are constant. Every component of the open set
\(\mathcal E_\tau\) contains at least one such interval, which proves
the component bound and the endpoint claim.

For real-algebraic input, the poles and zeros are algebraic. The linear
systems in Proposition~\ref{prop:enumeration} give algebraic representatives
of the candidates. Thus all coefficients in \eqref{eq:cut-polys} lie in an
explicit real algebraic number field. Exact root isolation, ordering,
and sign determination over this field give the intervals; these are standard
univariate operations in real algebraic geometry
\cite{BasuPollackRoy2006}.
\end{proof}

In applying this proposition, the roots used to partition the line must
themselves be evaluated. For example, \(E_z=0\) with \(B_z>0\),
\(U_z>0\), and \(C_z>0\) can satisfy the positive branch.
Such a point joins adjacent feasible cells. The appearance of a weak
inequality \(B_z\ge0\) causes no failure of openness: when \(B_z=0\) and
\(U_z,C_z>0\), one has \(E_z=4U_zC_z>0\).

The degree bound four concerns the parameter polynomials over the field
generated by the spectral data and the involution coefficients. The degree
of an endpoint over \(\Q\) can be larger.

\subsection{Explicit scaling and simultaneous half-plane margins}
\label{sec:margins}

For a feasible denominator \(D\), define
\begin{equation}\label{eq:margin}
 \gamma_D(t)=
 \min\left\{
  \min_{\omega\in\R\cup\{\infty\}}\real H_{D,t}(i\omega),
  \min_{z\in T_\tau}\bigl(-\real H_{D,t}(z)\bigr)
 \right\}.
\end{equation}
The first term is a strict positive-real margin. The second is the minimum
distance, measured by real part, of the reconstructed outer poles and zeros
from the imaginary axis. Normalization gives \(H_{D,t}(\infty)=1\),
so \(\gamma_D(t)\le1\).

\begin{proposition}[Optimal scaling for a fixed denominator]
\label{prop:margin}
Under \eqref{eq:positive-separation}, the choice
\begin{equation}\label{eq:optimal-plus}
 t_*=\frac{2}{r_-(D)+M_D}
\end{equation}
is admissible and maximizes \(\gamma_D(t)\) over all admissible scalings.
The maximum is
\[
 \gamma_D(t_*)=\frac{r_-(D)-M_D}{r_-(D)+M_D}>0.
\]
Under \eqref{eq:negative-separation}, the corresponding choice and value are
\begin{equation}\label{eq:optimal-minus}
 t_*=\frac{2}{r_+(D)+m_D},\qquad
 \gamma_D(t_*)=\frac{m_D-r_+(D)}{-m_D-r_+(D)}>0.
\end{equation}
If \(M_D>0\), respectively \(m_D<0\), the optimizer is unique.
If \(M_D=0\), respectively \(m_D=0\), the maximum is \(1\) and the displayed
choice is one of the optimizers.
\end{proposition}
\begin{proof}
On the positive branch,
\[
 \gamma_D(t)=\min\{1-tM_D,\ tr_-(D)-1\}.
\]
The decreasing and increasing affine functions have equal values at
\eqref{eq:optimal-plus}. The strict separation condition places that point
inside \(\mathcal J_D^+\). If \(M_D>0\), their intersection is the unique
maximum. If \(M_D=0\), the first function is constant and the maximum \(1\)
is attained for every \(t\ge2/r_-(D)\).
On the negative branch,
\[
 \gamma_D(t)=\min\{1-tm_D,\ tr_+(D)-1\},
\]
and the same argument gives \eqref{eq:optimal-minus}.
\end{proof}

The optimization in Proposition~\ref{prop:margin} fixes both the involution
and the denominator. It supplies a definite representative for every feasible
denominator; the remaining parameter may subsequently be selected to meet an
additional design condition.

\begin{corollary}[Rational reconstruction]\label{cor:rational}
Suppose \(G\in\Q(s)\) and an involution in \(\Inv(G)\) has a rational
representative \((a,b,c)\). If its feasible set is nonempty, the corresponding
class contains an admissible factorization with \(H,G_0\in\Q(s)\).
\end{corollary}
\begin{proof}
Choose a rational \(\theta\) in an open feasible denominator interval,
and then a rational \(t\) in its open scaling interval.
The normalized inner function has rational coefficients.
For fixed rational \(G,H\), the coefficients of the unique outer factor
are obtained from the rational coefficient identity \(G=G_0\circ H\).
After a normalization of its numerator and denominator, this is a consistent
linear system over \(\Q\), and thus has a rational solution.
Uniqueness of the outer rational function identifies that solution with
\eqref{eq:outer}.
\end{proof}

\section{Complete classification for quadratic input}
\label{sec:lowdegree}

For an input of degree two, the outer function necessarily has degree one.
The constrained existence question then has a closed coefficient answer.

\begin{theorem}[Quadratic input]\label{thm:degree-two}
Let
\[
 G(s)=k\,\frac{s^2+u_1s+u_0}{s^2+v_1s+v_0}\in\Sn2,
 \qquad k>0.
\]
The following conditions are equivalent:
\begin{enumerate}[label=(\roman*)]
 \item \(G\) admits an admissible quadratic factorization;
 \item \(G\in\SPR_0^{(2)}\);
 \item
 \begin{equation}\label{eq:degree-two-inequality}
 u_1v_1>(\sqrt{u_0}-\sqrt{v_0})^2.
 \end{equation}
\end{enumerate}
When these conditions hold, \(\mathcal F_2(G)\) has exactly one element.
Otherwise it is empty.

A factorization can be constructed as follows. Put
\[
 \delta_G=\min_{s\in\halfcompact}\real G(s)>0,\qquad
 M_G=\max_{s\in\halfcompact}|G(s)|,
 \qquad \ell=\delta_G/2,
\]
choose \(R>2M_G^2/\delta_G\), and set
\begin{equation}\label{eq:degree-two-construction}
 H(s)=\frac{G(s)-\ell}{R-G(s)},\qquad
 G_0(w)=\frac{Rw+\ell}{w+1}.
\end{equation}
\end{theorem}
\begin{proof}
An admissible degree-one outer function has the form
\[
 G_0(w)=\kappa\frac{w+b}{w+a},\qquad a,b,\kappa>0,\quad a\ne b.
\]
For \(\real w\ge0\),
\[
 \real G_0(w)
 =\kappa\frac{|w|^2+(a+b)\real w+ab}{|w+a|^2}>0.
\]
The half-plane property of the inner factor therefore implies (ii).

Conversely, suppose (ii). Lemma~\ref{lem:halfplane} gives
\(\delta_G>0\), and compactness gives \(M_G<\infty\).
Since \(M_G\ge\delta_G\), the chosen \(R\) exceeds \(M_G\).
For \eqref{eq:degree-two-construction},
\[
 \real H(s)
 =\frac{R(\real G(s)-\ell)+\ell\real G(s)-|G(s)|^2}
        {|R-G(s)|^2}
 \ge
 \frac{R\delta_G/2+\delta_G^2/2-M_G^2}{|R-G(s)|^2}>0
\]
on \(\halfcompact\). There is no denominator zero on \(\halfcompact\).
If \(G=P/Q\) is reduced, the polynomials \(P-\ell Q\) and \(RQ-P\)
have degree two because
\(\ell<G(\infty)<R\). They are coprime: a common root would imply
\((R-\ell)Q=0\), hence \(P=Q=0\).
Thus \(H\) has degree two, is biproper, has a Hurwitz denominator, and
has positive value at infinity. The outer function in
\eqref{eq:degree-two-construction} has pole \(-1\), zero \(-\ell/R\),
and positive gain \(R\), so it belongs to \(\Sn1\).
The composition identity is direct.

Finally, the Hurwitz conditions give \(u_0,u_1,v_0,v_1>0\).
After removing the positive scalar \(k\), the frequency numerator is
\[
 x^2+(u_1v_1-u_0-v_0)x+u_0v_0,\qquad x\ge0.
\]
By Lemma~\ref{lem:spr-test}, its strict positivity is equivalent to
\[
 u_1v_1-u_0-v_0>-2\sqrt{u_0v_0},
\]
which is \eqref{eq:degree-two-inequality}.
The quadratic extension \(\R(s)/\R(G)\) has exactly one nontrivial
automorphism. Proposition~\ref{prop:fixedfield} therefore gives exactly
one algebraic quadratic class, and hence the asserted admissible class count.
\end{proof}

\begin{corollary}[A complete boundary family]\label{cor:boundary-family}
For \(\rho>1\), set
\[
 G_\rho(s)=\frac{s^2+s+1}{s^2+s+\rho}.
\]
Then \(G_\rho\in\Sn2\), and an admissible quadratic factorization exists
exactly when \(1<\rho<4\). At \(\rho=4\),
\[
 \real G_4(i\omega)=
 \frac{(\omega^2-2)^2}{(4-\omega^2)^2+\omega^2},
\]
so strict positive realness fails at \(\omega=\pm\sqrt2\).
For \(\rho>4\), the real part is negative at some frequency.
\end{corollary}
\begin{proof}
The quadratic input criterion reduces to
\(1>(1-\sqrt{\rho})^2\), which is \(\rho<4\) for \(\rho>1\).
The boundary formula follows by direct substitution.
If \(\rho>4\), the frequency numerator \(x^2-\rho x+\rho\)
takes the negative value \(\rho-\rho^2/4\) at \(x=\rho/2\).
\end{proof}

\section{Exact identification and reconstruction}
\label{sec:algorithm}

The characterization gives an exact procedure for input with real-algebraic
coefficients. A complex pole or zero is represented by its real and imaginary
parts as real algebraic numbers. All sign decisions are exact. Arbitrary
real coefficients retain the mathematical characterization of
Corollary~\ref{cor:complete}; the computational statement below uses the
specified algebraic input model.

\begin{theorem}[Exact decision and complete output]\label{thm:algorithm}
For \(G\in\Sn n\) with real-algebraic coefficients, the following procedure
terminates and returns all admissible quadratic factor classes, their
complete normalized parameter families, and an explicit representative
of every nonempty class.
\begin{enumerate}[label=\arabic*.]
\item If \(n\) is odd, return the empty set.
Otherwise compute the exact simple poles and zeros.
\item Generate and filter the candidates by
Proposition~\ref{prop:enumeration}. Alternatively, use
Proposition~\ref{prop:bivariate} over the real algebraic numbers.
\item For each retained \(\tau\), choose a chart in \eqref{eq:charts} and a
representative set \(T_\tau\). Form the polynomials
\eqref{eq:UV}--\eqref{eq:E}.
\item Isolate and order all real roots of the nonzero polynomials
\eqref{eq:cut-polys}. On each complementary open interval and at every root,
check both Hurwitz inequalities \(d_0(\theta)>0,d_1(\theta)>0\) and the
logical conditions of Theorem~\ref{thm:quartic}.
Merge the feasible cells into open intervals.
\item Discard the candidate if no interval remains. Otherwise record its
intervals, the positive or negative branch on each interval, and the scaling
intervals \eqref{eq:tplus}--\eqref{eq:tminus}.
\item Choose a parameter in any retained interval. Compute the boundary
extrema using \eqref{eq:critical-frequencies}, choose \(t_*\) from
Proposition~\ref{prop:margin}, and reconstruct \(G_0\) by
\eqref{eq:outer}.
\end{enumerate}
The candidate-generation stage uses at most \((n-1)^2\) projective
candidates. For each retained candidate, the analytic stage uses at most
\(4n+2\) parameter polynomials, all of degree at most four.
\end{theorem}
\begin{proof}
The completeness of the algebraic list is
Proposition~\ref{prop:enumeration}. Each listed coefficient is algebraic.
The parameter conditions are exactly those in
Theorem~\ref{thm:quartic}; root isolation and sign evaluation produce all
their solutions by Proposition~\ref{prop:intervals}.
There are finitely many such operations. A nonempty interval contains a
rational sample point, and the extrema at that point are algebraic by
\eqref{eq:critical-frequencies}. The displayed choice of \(t_*\) is therefore
algebraic and belongs to the required interval. Reconstruction is exact
by Proposition~\ref{prop:reconstruction}. Conversely every admissible
factorization lies in one retained class and is described by its recorded
parameter and scaling intervals. The operation counts follow from
\eqref{eq:two-pairs} and \eqref{eq:cut-polys}.
\end{proof}

The bounds in Theorem~\ref{thm:algorithm} count candidates and polynomial
degrees. Root-field construction and arithmetic heights enter a bit-complexity
analysis separately. The procedure returns an algebraic reason for exclusion:
failure of the fixing-group test, an empty Hurwitz denominator domain,
or an empty set of feasible sign cells. No frequency sampling is needed for
any of these decisions.

\section{Inverse identification and obstructions}
\label{sec:examples}

The following examples identify all quadratic classes directly from the
input rational function and determine which classes are admissible.

\subsection{A quartic input with one class and two feasible intervals}\label{sec:one-class}
Consider the coefficient input
\[
 G(s)=\frac{60s^4+453s^3+1428s^2+2163s+1368}
 {60s^4+430s^3+1320s^2+1970s+1260}.
\]
Its numerator and denominator factor as
\[
 P(s)=3(4s^2+15s+19)(5s^2+19s+24),\qquad
 Q(s)=10(2s^2+7s+9)(3s^2+11s+14).
\]
The four quadratic factors are Hurwitz, have negative discriminants, and
have no common roots. Thus the input is stable, minimum-phase, biproper,
and has simple poles and zeros, with $G(\infty)=1$.

Direct coefficient arithmetic gives
\[
 \frac{P(u)Q(v)-P(v)Q(u)}{u-v}
 =-60(uv+u+v-1)R(u,v),
\]
where
\begin{align*}
 R(u,v)={}&23u^2v^2+85u^2v+108u^2+85uv^2+314uv\\
 &+399u+108v^2+399v+507.
\end{align*}
As a quadratic polynomial in $u$, its discriminant is
\[
 \operatorname{disc}_u R
 =-2711v^4-20048v^3-62534v^2-94176v-59823.
\]
This quartic is squarefree: its discriminant is $63880506703872\ne0$.
Consequently it is not a square in $\mathbb C(v)$, so $R$ has no factor
linear in $u$ over $\mathbb C(v)$. In particular, it has no additional
nondegenerate symmetric factor of bidegree $(1,1)$. Hence the unique
quadratic right-factor class is determined by
\[
 [a:b:c]=[1:1:-1],\qquad
 \tau(s)=-\frac{s-1}{s+1}.
\]

All normalized representatives of this class with Hurwitz denominator have
\[
 D_d(s)=s^2+ds+d+1,\qquad d>0,\qquad
 H_{d,t}(s)=1-t\frac{s+1}{D_d(s)},\qquad t\ne0.
\]
Write $L_d=(s+1)/D_d$. Since
\[
 L_d=\frac{L_4}{1+(d-4)L_4},
\]
and the four spectral fibers satisfy $L_4(z)=k+1$, $k=1,2,3,4$, their
values are
\[
 L_d(z)=\frac{1}{d-4+1/(k+1)}.
\]
The four denominators must be nonzero. They have one common sign precisely
when $d<7/2$ or $d>19/5$; for $7/2<d<19/5$ at least two have opposite
signs, except at excluded zero denominators. Thus the spectral inequalities
$tL_d(z)>1$ are equivalent to
\[
 \begin{cases}
 t<d-19/5,&0<d<7/2,\\
 t>d-7/2,&d>19/5.
 \end{cases}
\]
These spectral inequalities must also be intersected with the SPR interval
in $t$.

For any fixed $d$, frequency-domain positivity of $1-tL_d$ is an open
interval of $t$ containing zero. This elementary convexity permits an
exact threshold test. In the positive case, an admissible $t>d-7/2$ exists
if and only if the threshold $t_+=d-7/2$ lies strictly inside the SPR
interval. At this threshold,
\[
 H_{d,t_+}(s)=\frac{s^2+(7/2)s+9/2}{D_d(s)},
\qquad
 p=\frac{5d-11}{2}>0,\quad r=\frac92(d+1)>0
\]
for every $d>19/5$. Hence all such $d$ are feasible.

In the negative case, the corresponding threshold is $t_-=d-19/5$. At
that value,
\[
 H_{d,t_-}(s)=\frac{s^2+(19/5)s+24/5}{D_d(s)},
\qquad
 p=\frac{14d-29}{5},\quad r=\frac{24}{5}(d+1).
\]
For $d\ge29/14$, the SPR inequality is immediate. For $0<d<29/14$, it is
\[
 196d^2-1292d+361<0.
\]
The smaller root of this quadratic is
\[
 d_* =\frac{323-76\sqrt{15}}{98},
\]
and the larger root exceeds $29/14$. Therefore the complete set of
feasible denominator parameters is
\[
 (d_*,7/2)\ \cup\ (19/5,\infty).
\]
At $d=d_*$, the necessary spectral threshold is an endpoint of the SPR
interval, so strict feasibility fails. The endpoints $7/2$ and $19/5$
make one of the spectral evaluations infinite.

For the particular denominator $d=4$, one has
\[
 \operatorname{Re}L_4(i\omega)
 =\frac{3x+5}{x^2+6x+25},\qquad x=\omega^2\ge0.
\]
Its minimum on the compactified half-line is zero and its maximum is
\[
 M_4=\frac{\sqrt{10}-1}{8},
\qquad
 x_{\max}=\frac{-5+4\sqrt{10}}3.
\]
Consequently the full scaling interval for this denominator is
\[
 \frac12<t<\frac{8(1+\sqrt{10})}{9}.
\]
For every $t$ in this interval, reconstruction gives
\[
 G_{0,t}(w)=\frac3{10}
 \frac{(w-1+4t)(w-1+5t)}{(w-1+2t)(w-1+3t)}.
\]
All of its poles and zeros are negative, simple, and distinct, and the
identity $G=G_{0,t}\circ H_{4,t}$ holds exactly. Choosing $t=1$ yields
\[
 H_{4,1}(s)=\frac{s^2+3s+4}{s^2+4s+5},\qquad
 G_{0,1}(w)=\frac3{10}\frac{(w+3)(w+4)}{(w+1)(w+2)}.
\]

For the denominator $d=4$, Proposition~\ref{prop:margin} selects
\[
 t_* = \frac{16}{15+\sqrt{10}},\qquad
 \gamma_* = \frac{17-\sqrt{10}}{15+\sqrt{10}}.
\]
Indeed $r_-=2$ and
$\gamma_4(t)=\min\{1-t(\sqrt{10}-1)/8,\ 2t-1\}$, whose two affine
terms agree at $t_*$. This gives an explicit admissible representative
with maximal simultaneous margin for this denominator.

\subsection{An even-degree algebraic obstruction}\label{sec:algebraic-failure}
Consider
\[
 G_{\rm alg}(s)=\frac{(s+5)(s+6)(s+7)(s+8)}
 {(s+1)(s+2)(s+3)(s+4)}.
\]
All poles and zeros are simple negative integers. A quadratic right factor
would give an involution that pairs the four poles without fixed points.
There are exactly three possible pole pairings. Their corresponding
involutions fail to preserve the zero set, as the following exact check
shows:
\[
\begin{array}{c|c|c}
 \text{Pole pairs}&[a:b:c]&\tau(-5)\\ \hline
 \{-1,-2\},\{-3,-4\}&[2:5:11]&-14/5\\
 \{-1,-3\},\{-2,-4\}&[2:5:14]&-11/5\\
 \{-1,-4\},\{-2,-3\}&[0:1:5]&0
\end{array}
\]
None of the values in the last column belongs to $\{-5,-6,-7,-8\}$.
Hence $G_{\rm alg}$ has no real quadratic right factor, before any SPR
constraint is imposed.

\subsection{An analytic obstruction despite an SPR right factor}\label{sec:analytic-failure}
Let
\[
 G_*(s)=\frac{s^2+s+1}{s^2+s+9}.
\]
The poles and zeros are simple and have real part $-1/2$. Its quadratic
fiber involution is $\tau(s)=-s-1$, but
\[
 \operatorname{Re}G_*(i\sqrt2)=-\frac5{51}<0.
\]
Theorem~\ref{thm:degree-two} therefore excludes every
factorization satisfying the prescribed stable outer-factor conditions.
Nevertheless,
\[
 G_* = \widehat G_0\circ\widehat H,\qquad
 \widehat H(s)=\frac{s^2+s+1}{s^2+s+2},\qquad
 \widehat G_0(w)=\frac{w}{8-7w}.
\]
Here $\widehat H$ is SPR because its frequency numerator is
$(\omega^2-1)^2+1$. The pole of $\widehat G_0$ is $8/7$, so it is unstable.
This also distinguishes the constrained problem from a version in which
only the inner factor is required to be SPR.

\subsection{A quartic input with three admissible classes}\label{sec:three-classes}
Set $x=s+4$ and consider
\[
 G_3(s)=\frac{x^4+3x^2+1}{x^4+4x^2+1}.
\]
Each polynomial $y^2+ky+1$, for $k=3,4$, has distinct negative roots.
Thus all poles and zeros of $G_3$ are simple, have real part $-4$, and are
mutually distinct. In the $x$ coordinate, the coefficient calculation is
\[
 \frac{P(u)Q(v)-P(v)Q(u)}{u-v}
 =(u+v)(uv-1)(uv+1).
\]
The three factors give precisely the involutions
\[
 x\longmapsto-x,\qquad x\longmapsto1/x,\qquad x\longmapsto-1/x.
\]
All three classes satisfy the full analytic constraints. Explicit
representatives and outer factors are
\begin{align*}
 H_1(s)&=\frac{x^2+4}{x^2+1/4},&
 G_{0,1}(w)&=5\frac{w^2+28w+16}{w^2+208w+16},\\
 H_2(s)&=\frac{(x-1)^2}{(x+1)^2}=\frac{(s+3)^2}{(s+5)^2},&
 G_{0,2}(w)&=\frac{5w^2+6w+5}{6w^2+4w+6},\\
 H_3(s)&=\frac{x^2-3x-1}{x^2+3x-1}
       =\frac{s^2+5s+3}{s^2+11s+27},&
 G_{0,3}(w)&=\frac{14w^2+8w+14}{15w^2+6w+15}.
\end{align*}
In all three cases $G_3=G_{0,j}\circ H_j$. The SPR frequency parameters
$(p,r)$ are respectively
\[
 (111/4,325),\qquad (26,225),\qquad (25,81).
\]
They are strictly positive. Every outer numerator and denominator is a
Hurwitz quadratic with nonzero discriminant, and each numerator is coprime
to its denominator. Thus this example has exactly three admissible
M\"obius classes, attaining the general bound $n-1$ for $n=4$.
The repeated numerator and denominator roots of $H_2$ are allowed: the
simple-spectrum hypothesis concerns $G_3$ and the outer factors, and the
chosen spectral fibers of $H_2$ are unramified.

\section{Dimension and perturbations of admissible inputs}
\label{sec:dimension}

For even \(n\), the set of admissible inputs has codimension \(n-2\) in the
coefficient space of degree-\(n\) biproper functions. This quantifies the
restriction imposed by exact quadratic decomposition, even though all spectral
and positivity conditions on a given factorization are open.

\begin{proposition}[Dimension of the admissible input set]\label{prop:dimension}
Let \(n=2m\ge2\). In the \((2n+1)\)-dimensional real coefficient space of
reduced biproper degree-\(n\) functions, the set
\[
 \mathcal D_n=\{G\in\Sn n:\mathcal F_2(G)\ne\varnothing\}
\]
is a nonempty semialgebraic set of dimension \(n+3\).
Its codimension is \(n-2\). In particular, for \(n\ge4\) it has empty
interior in \(\Sn n\).
\end{proposition}
\begin{proof}
A reduced biproper degree-\(k\) function is described by a monic denominator,
an arbitrary degree-\(k\) numerator, and a nonzero leading numerator
coefficient, giving \(2k+1\) real parameters.
Consider pairs \((G_0,H)\) of degrees \(m,2\) satisfying the required
outer and inner conditions and such that \(G_0\circ H\) has simple poles
and zeros. They form an open semialgebraic subset \(\mathcal U\) of a
coefficient space of dimension
\[
 (2m+1)+5=n+6.
\]
Openness of the SPR condition follows from uniform strict positivity on
the compactified imaginary axis. Simplicity of the composite spectrum
excludes finitely many critical-value incidences, an open condition.
Semialgebraicity follows from the quadratic SPR test, Hurwitz inequalities,
and nonvanishing discriminants and resultants.

The set \(\mathcal U\) is nonempty. Choose
\(H=(s^2+3s+4)/(s^2+4s+5)\), and choose \(m\) distinct negative real outer
poles and \(m\) distinct negative real outer zeros, with all \(2m\) values
different and avoiding the finitely many critical values of \(H\).
Lemma~\ref{lem:halfplane} places their preimages in \(\CM\), and avoidance
of the critical values makes them simple.

The composition map \(\mathcal U\to\mathcal D_n\) is semialgebraic and
surjective, so its image \(\mathcal D_n\) is semialgebraic.
For fixed \(G\), its fiber is a finite union of M\"obius reparametrization
orbits intersected with \(\mathcal U\), by
Propositions~\ref{prop:fixedfield} and~\ref{prop:finite}.
The action
\[
 (G_0,H)\longmapsto(G_0\circ\phi^{-1},\phi\circ H)
\]
is free, since \(\phi\circ H=H\) with \(H\) nonconstant implies
\(\phi=\mathrm{id}\). Each orbit has dimension three.
At an admissible pair all the defining conditions are strict and the
degrees persist, so its intersection with \(\mathcal U\) contains a
three-dimensional relatively open neighborhood. Every nonempty fiber
therefore has dimension three. Hardt's triviality theorem and additivity
of dimension on products
\cite[Theorem~5.45 and Proposition~5.28]{BasuPollackRoy2006} give
\[
 \dim\mathcal D_n=(n+6)-3=n+3.
\]
The final assertion follows by comparing with \(2n+1\).
\end{proof}

For a fixed involution and a feasible denominator, the strict separation
conditions persist under small changes of the denominator parameter.
If \(t\) also varies within its admissible interval, the inner and outer
half-plane margins stay positive. More generally, small changes of an
admissible pair \((G_0,H)\), preserving degrees and the strict spectral
conditions, remain admissible and yield nearby inputs. Proposition~\ref{prop:dimension}
specifies why unrestricted changes of the input coefficients can remove
an exact decomposition when \(n\ge4\).

Within each admissible quadratic class, the denominator remains free to vary
over the intervals determined by Theorem~\ref{thm:quartic}.
Proposition~\ref{prop:margin} gives the optimal scaling for each such choice.

\end{document}